\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,enumitem}
\usepackage{xcolor}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,bookmarksnumbered=true]{hyperref}
\usepackage{bookmark}
\hypersetup{pdftitle={Independent disorder in critical planar percolation},pdfauthor={Yan Ru Pei},pdfkeywords={critical percolation, quenched disorder, random environment, noise sensitivity, conformal loop ensemble, arm exponents}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\setlist[enumerate]{label=(\roman*),itemsep=2pt,topsep=4pt}

\newcommand{\Z}{\mathbb Z}
\newcommand{\T}{\mathbb T}
\newcommand{\N}{\mathbb N}
\newcommand{\Pp}{\mathbb P}
\newcommand{\E}{\mathbb E}
\newcommand{\1}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\La}{\Lambda}
\newcommand{\cF}{\mathcal F}
\newcommand{\cL}{\mathcal L}
\newcommand{\cS}{\mathcal S}
\newcommand{\cA}{\mathcal A}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\CLE}{\mathrm{CLE}}
\newcommand{\piv}{\text{ pivotal}}
\newcommand{\paperdoi}{10.5281/zenodo.25576637}
\makeatletter\g@addto@macro\bfseries{\boldmath}\makeatother

\title{Independent disorder in critical planar percolation}
\author{Yan Ru Pei\\[2pt]\small\href{mailto:yanrpei@gmail.com}{\texttt{yanrpei@gmail.com}}}
\date{December 23, 2026\\[3pt]\small\href{https://doi.org/\paperdoi}{\texttt{https://doi.org/\paperdoi}}}
\begin{document}
\maketitle

\begin{abstract}
Give the sites of the triangular lattice, or the edges of the square lattice, independent random parameters with mean \(\frac12\) and variance bounded away from \(\frac14\), and then open each site or edge independently with its own parameter. We show that this disorder is irrelevant at large scales, whatever its strength. On both lattices, for every square-integrable observable of the clusters of diameter at least \(m\), the variance of its quenched mean is at most a constant times \(\pi(m)\) times its variance, where \(\pi(m)\) is the critical one-arm probability, and this order is optimal. For one arm and for an even number of alternating arms, the second moments of the quenched probabilities are comparable to the squares of the critical ones, and for almost every environment the quenched probabilities have the critical order up to a factor \(n^{o(1)}\). The disorder survives in a local amplitude: the quenched one-arm probability divided by the critical one converges in mean square to a random variable with mean one. We express its variance through the incipient infinite cluster, and it is constant only without disorder. On the triangular lattice, for almost every environment, all crossing probabilities converge to Cardy's formula, the loops converge to \(\CLE_6\), and these arm exponents take their critical values. For a triangle and in probability, the quenched Cardy formula is due to Avérous and Mahfouf. On the square lattice we obtain the same limits from a recent preprint of OpenAI. It is not yet refereed, and a public audit disputes its proof. The other results do not depend on it.
\end{abstract}

\section{Introduction}\label{sec:intro}

\subsection{Results for both lattices}\label{sec:both}

We consider site percolation on the triangular lattice \(\T\) and bond percolation on \(\Z^2\). Let \(V\) be the set of sites of \(\T\), or the set of edges of \(\Z^2\). An \emph{environment} is a family \(p=(p_v)_{v\in V}\) of independent random variables in \([0,1]\). It is \emph{admissible} if
\begin{equation}\label{eq:adm}
 \E p_v=\tfrac12,\qquad 4\Var p_v\le\rho\qquad\text{for all }v\in V,
\end{equation}
where \(\rho<1\) is fixed. If the \(p_v\) are identically distributed with mean \(\frac12\), then \(4\Var p_v=1-4\,\E[p_v(1-p_v)]\), and \eqref{eq:adm} holds for some \(\rho<1\) if and only if \(\Pp(0<p_v<1)>0\). The values \(0\) and \(1\) are allowed. Given \(p\), each \(v\) is open with probability \(p_v\) and closed otherwise, independently. We write \(P_p\) and \(E_p\) for this \emph{quenched} law, and \(\Pp\) and \(\E\) for the joint law of \(p\) and the configuration \(\omega\). Under \(\Pp\) the configuration is critical percolation. So all averages over the environment are those of critical percolation, and the question is how much the quenched probabilities depend on \(p\).

By Harris's criterion \cite{Harris} weak independent disorder should not change the critical behaviour if \(d\nu>2\). For planar percolation \(d\nu=\frac83\). We show that the disorder does not change the large-scale limits, however strong it is.

Let \(\La_n\) be the ball of radius \(n\) around \(0\) in the sup norm of the lattice basis, and let \(\pi(n)=\Pp(0\leftrightarrow\partial\La_n)\) be the critical one-arm probability. For \(\La\subset V\) let \(\cF_m(\La)\) be the \(\sigma\)-algebra generated by all open clusters and all closed clusters of \(\La\) of diameter at least \(m\).

\begin{theorem}\label{thm:info}
There are \(c,C\in(0,\infty)\), depending only on \(\rho\) and the lattice, such that for every admissible environment, every \(\La\subset V\), every \(m\ge1\) and every \(f\in L^2(\cF_m(\La))\)
\begin{equation}\label{eq:info}
 \Var(E_pf)\le C\,\pi(m)\Var(f).
\end{equation}
If \(4\Var p_v\ge\rho_0>0\) for some \(v\) whose ball of radius \(2m\) is contained in \(\La\), then there is a nonconstant \(f\in L^2(\cF_m(\La))\) with \(\Var(E_pf)\ge c\rho_0\,\pi(m)\Var(f)\).
\end{theorem}

So the squared maximal correlation between the environment and the large clusters is at most of the order of \(\pi(m)\), and under the last condition it is of this order. There is no restriction on the size of \(\La\) and no regularity condition on \(f\). For crossing events in Voronoi percolation, another model with a random environment, Ahlberg, Griffiths, Morris and Tassion \cite{AGMT} proved that the variance of the quenched probability is at most a negative power of the size. They also use the theorem of Schramm and Steif \cite{SS} on which our proof rests.

For \(j=1\), or \(j\) even, let \(A_j(r,n)\) be the event that there are \(j\) disjoint paths from \(\partial\La_r\) to \(\partial\La_n\) in \(\La_n\setminus\La_r\), which are open for \(j=1\) and alternate between open and closed in cyclic order for \(j\) even. For \(\Z^2\) a closed path is a path of dual edges whose primal edges are closed. Let \(\alpha_j(r,n)=\Pp(A_j(r,n))\). We always take \(r\ge r_j\), where \(r_j\) is a constant such that the event is possible for all \(n\).

\begin{theorem}\label{thm:arms}
Let \(p\) be admissible, and \(j=1\) or \(j\) even.
\begin{enumerate}
\item There is \(C_j<\infty\), depending only on \(j\), \(\rho\) and the lattice, such that for all \(n\ge r\ge r_j\)
\[
 \E\bigl[P_p(A_j(r,n))^2\bigr]\le C_j\,\alpha_j(r,n)^2 .
\]
\item For almost every \(p\) there is \(r_0(p,j)<\infty\) such that for every \(r\ge r_0(p,j)\)
\[
 P_p(A_j(r,n))=\alpha_j(r,n)\,n^{o(1)}\qquad(n\to\infty).
\]
\end{enumerate}
\end{theorem}

For Voronoi percolation the analogue of (i), for all \(j\), is a theorem of Vanneuville \cite[Theorem~1.4]{V}. That proof uses a martingale in the environment and second moments of quenched pivotal probabilities. Our proof of (i) follows this strategy for independent parameters, where it is shorter. The random radius \(r_0(p,j)\) in (ii) is needed since sites with \(p_v\in\{0,1\}\) can prevent arms at small distances.

The environment has a lasting effect on probabilities at a fixed point. Let \(\nu\) be the law of the incipient infinite cluster, that is, the limit of the laws \(\Pp(\,\cdot\mid0\leftrightarrow\partial\La_n)\) \cite{K86}. For finite \(S\subset V\) let \(\chi_S=\prod_{v\in S}\chi_v\), where \(\chi_v=1\) if \(v\) is open and \(\chi_v=-1\) if \(v\) is closed, and let \(\nu(\chi_S)\) be the expectation of \(\chi_S\) under \(\nu\).

\begin{theorem}\label{thm:amp}
Let \(p\) be admissible. There is a random variable \(W=W(p)\ge0\) with \(\E W=1\) such that
\[
 \frac{P_p(0\leftrightarrow\partial\La_n)}{\pi(n)}\longrightarrow W\qquad\text{in }L^2(\Pp)\text{ as }n\to\infty,
\]
and
\begin{equation}\label{eq:varW}
 \Var W=\sum_{\emptyset\ne S\subset V\text{ finite}}\nu(\chi_S)^2\prod_{v\in S}4\Var p_v<\infty .
\end{equation}
If \(W\) is almost surely constant, then \(p_v=\frac12\) almost surely for every \(v\). If \(0<p_v<1\) almost surely for every \(v\), then \(W>0\) almost surely.
\end{theorem}

The quotient in the theorem is the density of the law of \(p\), given \(0\leftrightarrow\partial\La_n\), with respect to the law of \(p\). So the environment seen from the incipient infinite cluster is absolutely continuous with respect to the original one, with density \(W\). On \(\T\) the set \(S=\{0\}\) contributes \(4\Var p_0\) to \eqref{eq:varW}, because \(0\) is open under \(\nu\). If the \(p_v\) are identically distributed, then \(\Var W\) depends on their law only through \(\Var p_v\), and we show in Section~\ref{sec:amp} that it is a strictly increasing function of \(\Var p_v\). The law of \(W\) is not determined by \(\Var p_v\). For example, let \(0<\sigma<\frac12\). If \(p_v=\frac12\pm\sigma\) with probability \(\frac12\) each, then \(W>0\) almost surely. If \(p_v\) is \(0\) or \(1\) with probability \(2\sigma^2\) each, and \(\frac12\) otherwise, then \(\Var p_v=\sigma^2\) as before, but \(\Pp(W=0)>0\).

\begin{proposition}\label{prop:cross}
Let \(Q_n\) be the event that the Euclidean square \([0,n]^2\) is crossed by an open path from left to right, and suppose that \(\rho_0\le4\Var p_v\le\rho\) for all \(v\), with \(0<\rho_0\le\rho<1\). Then
\[
 c\,n^2\alpha_4(r_4,n)^2\le\Var\bigl(P_p(Q_n)\bigr)\le C\,n^2\alpha_4(r_4,n)^2 ,
\]
where \(c,C\in(0,\infty)\) depend on \(\rho_0\), \(\rho\) and the lattice. On \(\T\) this is \(n^{-1/2+o(1)}\).
\end{proposition}

The upper bound has an analogue for Voronoi percolation, due to Vanneuville \cite[Theorem~1.6]{V}, who asks whether it is optimal \cite[Remark~1.7]{V}.

\subsection{Limits on the triangular lattice}\label{sec:tri}

A quad is a Jordan domain with four marked boundary points. The loops of \(\omega\) are the interfaces between open and closed clusters. The topology for collections of loops is defined in Section~\ref{sec:limit}.

\begin{theorem}\label{thm:limit}
Let \(p\) be an admissible environment on \(\T\). For almost every \(p\) the following holds.
\begin{enumerate}
\item As \(t\to\infty\) through the real numbers, for every quad \(Q\) the quenched probability \(P_p(tQ\text{ is crossed})\) converges to the value given by Cardy's formula for \(Q\).
\item As \(t\to\infty\) through the real numbers, the law under \(P_p\) of the collection of all loops of \(\omega\), scaled by \(1/t\), converges weakly to the full-plane \(\CLE_6\).
\item For \(j=1\) and for every even \(j\) there is \(r_0(p,j)<\infty\) such that for every \(r\ge r_0(p,j)\), as \(n\to\infty\),
\[
 P_p(A_1(r,n))=n^{-5/48+o(1)}\qquad\text{and}\qquad P_p(A_j(r,n))=n^{-(j^2-1)/12+o(1)}\quad(j\text{ even}).
\]
\end{enumerate}
\end{theorem}

The corresponding statements for critical percolation are inputs. They are the theorems of Smirnov \cite{Smirnov} for (i), of Camia and Newman \cite{CN} for (ii), whose limit process, constructed from \(\mathrm{SLE}_6\), is what is now called the full-plane \(\CLE_6\), and of Lawler, Schramm and Werner \cite{LSW} and Smirnov and Werner \cite{SW} for (iii).

Part of (i) is known. Benjamini, Kalai and Schramm \cite{BKS} introduced noise sensitivity. Their theorem on crossings implies that, if the \(p_v\) are independent and take the values \(\eps\) and \(1-\eps\) with probability \(\frac12\) each, the quenched probability of crossing a square on \(\Z^2\) tends to \(\frac12\) in probability. Avérous and Mahfouf \cite{AM} extended this to independent \(p_v\in[\eps,1-\eps]\) with mean \(\frac12\) \cite[Proposition~5.3]{AM}. On \(\T\) they proved Cardy's formula for the crossings of a triangle in such an environment, in probability and uniformly in the marked point \cite[Theorem~1.10]{AM}. New in (i) are the almost sure convergence for all real \(t\) and the statement for all quads at once. For one quad and in probability, the extension to general quads and to the values \(0\) and \(1\) follows from known results on noise sensitivity. Indeed, by \eqref{eq:var} below the variance of \(P_p(tQ\text{ is crossed})\) is at most \(\sum_{S\ne\emptyset}\rho^{|S|}\hat f(S)^2\), where \(f\) is the indicator of the crossing, and this tends to \(0\) by \cite[Corollary~8.1]{GPS}. Garban, Pete and Schramm also treat the case where the states of a given set of sites are revealed, that is, \(p_v\in\{0,1\}\) on this set and \(p_v=\frac12\) elsewhere \cite[Proposition~8.2]{GPS}. For Voronoi percolation Ahlberg, Griffiths, Morris and Tassion \cite{AGMT} proved the limit \(\frac12\) for squares in probability, and Ahlberg, de la Riva and Griffiths \cite{ARG} proved it almost surely. For critical site percolation on uniform random triangulations, where the lattice itself is random, scaling limits in the quenched sense were proved by Holden and Sun \cite{HS}.

We have not found Theorem~\ref{thm:info}, Theorem~\ref{thm:arms}(ii), Theorem~\ref{thm:amp} or Theorem~\ref{thm:limit}(ii) in the literature.

\subsection{Limits on the square lattice}\label{sec:status}

\begin{theorem}\label{thm:square}
Let \(p\) be an admissible environment on \(\Z^2\). For almost every \(p\) the statements (i), (ii) and (iii) of Theorem~\ref{thm:limit} hold for bond percolation on \(\Z^2\).
\end{theorem}

This theorem uses the preprint \cite{OAI} for critical percolation on \(\Z^2\): Theorem~1.2 there for (i), Theorem~1.1(ii) for (ii), and Corollary~1.3 for (iii). The other results of this paper do not use \cite{OAI}.

The preprint \cite{OAI} has not been refereed. We take the three statements as given. A public audit \cite{Jardine}, carried out with AI agents, concludes that the main theorem of \cite{OAI} is not established by the proof as written. It rates this finding critical, and reports that three further AI checks tried to refute it and did not. The objection concerns the power saving in (9.7) of \cite{OAI} (Section~9.3 there, Section~7.3 in the numbering of the audit), which is used to estimate mixed second differences of a certain function. According to the audit, its derivation never uses the differences. The same argument would then also bound the function itself, which contradicts other statements of \cite{OAI}, so that some step would have to be false. We considered this objection, again with AI assistance, and do not agree with it. The reason, given in the next sentences, uses the terms of \cite[Section~9]{OAI} and is not needed elsewhere in this paper. The function contains two insertions. Each of them is a sum over the position of a marked step on a lattice path which starts at a marked boundary point \(y\) (called \(p\) there). After taking differences only finitely many positions remain, all far from \(y\), and the path from \(y\) to them carries a plain string. So an insertion then costs only a constant. For the function itself the number of positions is of the order of the inverse mesh size. In the copies which are reflected an odd number of times the text gives no bound for this sum, because there the rule for deforming the path holds only in the other winding expansion. So the argument, as written, does not give a power saving for the function itself. The point is disputed, and Theorem~\ref{thm:square} depends on it. Our check does not replace peer review. The same input is used and discussed in \cite{Jordan}.

\subsection{Idea of the proof}

The Fourier expansion of a function \(f\) of critical percolation gives \(\Var(E_pf)=\sum_{S\ne\emptyset}\rho_S\hat f(S)^2\), where \(\rho_S\le\rho^{|S|}\). The theorem of Schramm and Steif bounds the Fourier weight at level \(k\) by \(k\) times the largest probability that a site is examined by an algorithm which determines \(f\). All clusters of diameter at least \(m\) meet a grid of mesh \(m/2\). If the grid is placed at random and all clusters that meet it are explored, then a site is examined with probability at most \(C\pi(m)\). This gives \eqref{eq:info} for all \(f\) at once. Limits for almost every environment follow from the limits for critical percolation by the Borel--Cantelli lemma and an approximation by countably many functions.

Arm events have small probability, and \eqref{eq:info} does not give a bound relative to \(\alpha_j(r,n)^2\). For Theorem~\ref{thm:arms}(ii) it is enough to cut the annulus into annuli of a large fixed ratio, to apply \eqref{eq:info} in each of them, and to join the arms by the generalized FKG inequality, which holds for every product measure. For Theorem~\ref{thm:arms}(i) we reveal the environment from the inside to the outside. The increments are controlled by \(\sum_v\E[P_p(v\piv)^2]\). For a site at distance of order \(R\) from the origin and from the boundary, this second moment is at most \(CR^{-2-\delta}\) times the square of the arm probability. So the sum over the scales converges. This also gives Theorem~\ref{thm:amp}: only the environment near the origin matters.

\section{Notation and inputs}\label{sec:inputs}

Both lattices are embedded in the plane as usual. We write \(|\cdot|\) for the sup norm in the lattice basis, which is \(1,e^{i\pi/3}\) for \(\T\), and measure distances and diameters in this norm. Let \(\La_n=\{|x|\le n\}\) and \(B(x,n)=x+\La_n\). An edge of \(\Z^2\) is located at its midpoint. The dual edge \(e^*\) is present if \(e\) is closed. A cluster of \(\La\subset V\) is a component of the open sites of \(\La\), or of the closed sites of \(\La\), for paths in \(\La\). For \(\Z^2\) open clusters are components of the graph of the open edges in \(\La\), closed clusters are components of the graph of the dual edges \(e^*\) that are present, with \(e\in\La\), and a cluster is recorded with its edges. We say \emph{site} for the elements of \(V\) in both cases. The letters \(c,C\) denote positive constants which depend only on \(\rho\), \(j\) and the lattice and can change from line to line.

We write \(\alpha_4(n)=\alpha_4(r_4,n)\) for \(n\ge r_4\) and \(\alpha_4(n)=1\) for \(n<r_4\), and \(A_4(v;n)\) for the event that there are four arms of alternating colours from \(v\) to \(\partial B(v,n)\). For \(n<1\) this is the sure event. We use the RSW, FKG and BK inequalities and the following facts for critical percolation, for both lattices: arm separation, the comparability \(\alpha_j(r,n)\asymp\alpha_j(r',n')\) if \(r/r'\) and \(n/n'\) are bounded above and below, and quasi-multiplicativity
\begin{equation}\label{eq:qm}
 \alpha_j(r,s)\,\alpha_j(s,n)\asymp\alpha_j(r,n),
\end{equation}
also for arms in a half-plane \cite{K87}, \cite[Theorem~10, Propositions~15 and~16, Section~4.6, Remark~25]{N}, \cite[Section~2.2]{GPS}. Moreover there is \(\delta\in(0,\frac14]\) with
\begin{equation}\label{eq:four}
 \alpha_4(r,n)\le C\Bigl(\frac rn\Bigr)^{1+\delta},
\end{equation}
see \cite[(2.6)]{GPS} for \(\Z^2\) and \cite[(2.5)]{GPS} for \(\T\). The probability of two arms of different colours in a half-plane, from distance \(r\) to distance \(n\), is of order \(r/n\) \cite[Theorem~23 and Section~4.6]{N}. We also need
\begin{equation}\label{eq:half}
 \pi(n)\ge c\Bigl(\frac hn\Bigr)^{1/2}\pi(h)\qquad(1\le h\le n).
\end{equation}
To see this, cover a segment of length \(n\) in the middle of \(\La_n\) by \(Cn/h\) balls of radius \(h\). With probability at least \(c\) there is an open crossing of \(\La_n\) that meets the segment, and then one of the balls is joined to distance \(n/4\) by two disjoint open paths. By BK \(c\le C(n/h)\,\Pp(\partial\La_h\leftrightarrow\partial\La_{n/4})^2\), and \eqref{eq:half} follows from \eqref{eq:qm}.

Under \(\Pp\) the functions \(\chi_S\) are orthonormal, and a function \(f\in L^2\) of finitely many sites has the expansion \(f=\sum_S\hat f(S)\chi_S\) with \(\hat f(S)=\E[f\chi_S]\).

\begin{theorem}[{\cite[Theorem~1.8]{SS}}]\label{thm:SS}
Let \(f\) be a real function of finitely many independent fair bits. Suppose that a randomized algorithm determines \(f\) and examines each bit with probability at most \(\delta_*\). Then \(\sum_{|S|=k}\hat f(S)^2\le\delta_*\,k\,\E f^2\) for every \(k\ge1\).
\end{theorem}

\section{The environment and the Fourier expansion}\label{sec:fourier}

Given \(p\) we have \(E_p\chi_S=\prod_{v\in S}(2p_v-1)\). The variables \(2p_v-1\) are independent, with mean \(0\) and variance \(\rho_v:=4\Var p_v\le\rho\). With \(\rho_S=\prod_{v\in S}\rho_v\) we get
\begin{equation}\label{eq:var}
 \Var(E_pf)=\sum_{S\ne\emptyset}\rho_S\hat f(S)^2 .
\end{equation}
For \(U\subset V\) let \(p^U\) be the environment that equals \(p\) on \(U\) and \(\frac12\) outside \(U\). It is again admissible, and \(\E[E_pf\mid p|_U]=E_{p^U}f\). For \(U\subset U'\)
\begin{equation}\label{eq:incr}
 \E\bigl(E_{p^{U'}}f-E_{p^U}f\bigr)^2=\sum_{S\subset U',\,S\not\subset U}\rho_S\hat f(S)^2 .
\end{equation}
A site \(v\) is \emph{pivotal} for an event \(A\) if changing the state of \(v\) changes whether \(A\) occurs. For \(f=\1_A\) let \(\nabla_vf\) be the value of \(f\) with \(v\) open minus its value with \(v\) closed. Then \(|\nabla_vf|=\1\{v\piv\}\) and \(\nabla_vf=2\sum_{S\ni v}\hat f(S)\chi_{S\setminus\{v\}}\). In \eqref{eq:incr} each \(S\) contains some \(v\in U'\setminus U\). So
\begin{equation}\label{eq:piv}
\begin{aligned}
 \E\bigl(P_{p^{U'}}(A)-P_{p^U}(A)\bigr)^2
 &\le\sum_{v\in U'\setminus U}\rho_v\sum_{v\in S\subset U'}\rho_{S\setminus\{v\}}\hat f(S)^2\\
 &\le\frac\rho4\sum_{v\in U'\setminus U}\E\bigl[P_{p^{U'}}(v\piv)^2\bigr].
\end{aligned}
\end{equation}

\section{Large clusters: proof of Theorem~\ref{thm:info}}\label{sec:info}

\begin{proof}[Upper bound for finite \(\La\)]
We may assume \(m\ge16\). Let \(L=\lfloor m/2\rfloor\) and let \(u\) be uniform in \(\{0,\dots,L-1\}^2\). Let \(G_u\) be the union of the lines \(\{x_1\in u_1+L\Z\}\) and \(\{x_2\in u_2+L\Z\}\) in the lattice basis. A connected set of diameter at least \(m\) is not contained in a cell of this grid, so it meets \(G_u\), and a cluster of diameter at least \(m\) has a point at distance at most \(1\) from \(G_u\).

The algorithm chooses \(u\) and examines all \(v\in\La\) within distance \(2\) of \(G_u\). Then it explores all open and all closed clusters of \(\La\) that contain a point within distance \(1\) of \(G_u\): whenever a point is found to belong to such a cluster, all its neighbours in \(\La\) are examined. For \(\Z^2\) these are the edges of \(\La\) which are incident to a vertex of the open cluster, and the edges whose dual is incident to a dual vertex of the closed cluster. In the end all these clusters are known, and it is known that they are complete. They include all clusters of diameter at least \(m\), so \(f\) is determined.

If \(v\) is examined, then \(v\) is within distance \(2\) of \(G_u\), or some point within distance \(2\) of \(v\) is joined by an open path or by a closed path to a point within distance \(1\) of \(G_u\). If \(v\) has distance \(h\ge8\) from \(G_u\), this has probability at most \(C\pi(\lfloor h/2\rfloor)\le C\pi(h)\), by the symmetry between open and closed, or by self-duality for \(\Z^2\). For fixed \(v\) the integer part of the distance from \(v\) to \(G_u\) takes each value with probability at most \(C/L\). So by \eqref{eq:half} the algorithm examines \(v\) with probability at most
\[
 \delta_*\le\frac CL\sum_{h=1}^L\pi(h)\le\frac CL\,\pi(L)\sum_{h=1}^L\Bigl(\frac Lh\Bigr)^{1/2}\le C\pi(L)\le C\pi(m).
\]
The function \(f-\E f\) has the same coefficients as \(f\) for \(S\ne\emptyset\). By \eqref{eq:var} and Theorem~\ref{thm:SS}
\[
 \Var(E_pf)\le\sum_{k\ge1}\rho^k\sum_{|S|=k}\hat f(S)^2\le\delta_*\Var(f)\sum_{k\ge1}k\rho^k=\frac{\rho}{(1-\rho)^2}\,\delta_*\Var(f).\qedhere
\]
\end{proof}

\begin{proof}[Upper bound for infinite \(\La\)]
All clusters are finite almost surely, and both sides of \eqref{eq:info} are continuous in \(L^2\). By martingale convergence it is enough to treat bounded functions \(f\) of the clusters of \(\La\) of diameter at least \(m\) that meet \(\La_R\), for some \(R\). For \(N>R+m+2\) let \(E_N\) be the event that no cluster of \(\La\cap\La_N\) which meets \(\La_R\) comes within distance \(2\) of \(\partial\La_N\). On \(E_N\) these clusters are the clusters of \(\La\) that meet \(\La_R\). So \(f\1_{E_N}\) is measurable with respect to \(\cF_m(\La\cap\La_N)\), and \eqref{eq:info} holds for it. Since \(f\1_{E_N}\to f\) in \(L^2\), it holds for \(f\).
\end{proof}

\begin{proof}[Lower bound]
Let \(f\) be the indicator of the event that \(v\) is open and that its open cluster in \(\La\) has diameter at least \(m\). Since \(f=0\) if \(v\) is closed, \(\hat f(\{v\})=\E f\). Also \(\E f\ge c\pi(m)\) and \(\Var f\le\E f\). By \eqref{eq:var} \(\Var(E_pf)\ge\rho_0(\E f)^2\ge c\rho_0\,\pi(m)\Var(f)\).
\end{proof}

An open or closed path which crosses a region between two sets at distance at least \(m\) lies in one cluster of this region of diameter at least \(m\). So events which are expressed by the existence of such crossings, disjoint and in prescribed places, are in \(\cF_m\) of the region. In particular \(A_j(s,Ms)\) is in \(\cF_{(M-1)s-1}(\La_{Ms}\setminus\La_s)\). By RSW there is \(a\in(0,1)\) with
\begin{equation}\label{eq:a}
 \pi(m)\le Cm^{-a}\qquad(m\ge1).
\end{equation}

\section{Limits for almost every environment}\label{sec:limit}

In this section we prove Theorem~\ref{thm:limit}(i) and (ii) and the corresponding statements of Theorem~\ref{thm:square}. The proofs are the same. The lattices differ only in the source of the limits for critical percolation: these are \cite{Smirnov} and \cite{CN} for \(\T\), and \cite[Theorems~1.2 and~1.1(ii)]{OAI} for \(\Z^2\).

\subsection{Crossing probabilities}

Let \(O(\omega)\) be the union of the open edges for \(\Z^2\), and the union of the segments between adjacent open sites for \(\T\). We say that \(tQ\) is crossed if \(O(\omega)\) contains a path in the closure of \(tQ\) that joins the two chosen boundary arcs.

\begin{lemma}\label{lem:sandwich}
Let \(Q\) be a quad and \(\eps>0\). There are quads \(Q^-,Q^+\) with polygonal boundary and with rational vertices and marked points, whose Cardy values differ from that of \(Q\) by at most \(\eps\), and \(\lambda_0<1\), such that for \(\lambda\in[\lambda_0,1]\) every path that crosses \(\lambda Q^-\) contains a path that crosses \(Q\), and every path that crosses \(Q\) contains a path that crosses \(\lambda Q^+\).
\end{lemma}

\begin{proof}
By the Schoenflies theorem there is a homeomorphism \(\Phi\) of the plane which maps \([0,1]^2\) to the closure of \(Q\), and the left and right sides to the two chosen arcs. For small \(s>0\) let \(Q^-_s=\Phi((-s,1+s)\times(s,1-s))\) and \(Q^+_s=\Phi((s,1-s)\times(-s,1+s))\), with the images of the left and right sides as arcs. Let \(Q^-\) be a quad whose boundary, with the marked points, has a parametrization uniformly close to that of \(Q^-_s\), and let \(\lambda\) be close to \(1\). Apply \(\Phi^{-1}\) to a path that crosses \(\lambda Q^-\). The result stays in \([-\frac32s,1+\frac32s]\times[\frac s2,1-\frac s2]\). At one end its first coordinate is less than \(-\frac s2\), and at the other end it is larger than \(1+\frac s2\). So it contains a path in \([0,1]^2\) from the left to the right side. The argument for \(Q^+\) is the same. As \(s\to0\) and the approximations improve, the boundary curves converge uniformly to that of \(Q\), with the marked points. By Radó's theorem \cite{Pom} the normalized conformal maps from the disc converge uniformly on the closed disc. So the cross-ratios of the marked points converge, and so do the Cardy values.
\end{proof}

\begin{proof}[Proof of (i)]
For critical percolation \(\Pp(tQ\text{ is crossed})\) converges to the Cardy value of \(Q\), for every quad. The precise definition of a crossing on the lattice plays no role here, by Lemma~\ref{lem:sandwich}. For \(\Z^2\) apply \cite[Theorem~1.2]{OAI} to lattice approximations of \(Q^-\) and \(Q^+\). Let \(Q\) be a quad and \(b>0\) the distance of its two arcs. For large \(t\) a path that crosses \(tQ\) lies in one open cluster of diameter at least \(cbt\) of the set of all sites within distance \(2\) of \(tQ\). By Theorem~\ref{thm:info} and \eqref{eq:a} the variance of \(P_p(tQ\text{ is crossed})\) is at most \(C_Qt^{-a}\).

For \(\ell\in\N\) let \(t_k=t_k(\ell)=e^{k/\ell}\). By Chebyshev's inequality and the Borel--Cantelli lemma, for almost every \(p\)
\[
 P_p(t_kQ\text{ is crossed})\longrightarrow\text{Cardy value of }Q\qquad(k\to\infty)
\]
simultaneously for all \(\ell\) and all quads \(Q\) with polygonal boundary and rational vertices and marked points. Fix such a \(p\). Let \(Q\) be any quad and \(\eps>0\). Take \(Q^\pm\) and \(\lambda_0\) from Lemma~\ref{lem:sandwich}, and \(\ell\) with \(e^{-1/\ell}\ge\lambda_0\). For \(t\in[t_k,t_{k+1}]\) put \(\lambda=t_k/t\). Then
\[
 P_p(t_kQ^-\text{ is crossed})\le P_p(tQ\text{ is crossed})\le P_p(t_kQ^+\text{ is crossed}).
\]
Let \(k\to\infty\) and then \(\eps\to0\).
\end{proof}

\subsection{Loops}

The loops of \(\omega\) are the boundary curves between open and closed clusters. They are curves on the hexagonal lattice for \(\T\) and on the medial lattice for \(\Z^2\). Let \(\Delta\) be the spherical metric on the sphere, and \(d(\gamma,\gamma')\) the uniform distance of closed curves with respect to \(\Delta\), up to reparametrization, where the direction may be reversed. We consider countable collections \(\cL\) of nonconstant loops with finitely many loops of diameter larger than \(\eps\) for each \(\eps>0\).
\begin{itemize}[itemsep=2pt,topsep=4pt]
\item For \(\T\) let \(d_*(\cL,\cL')\) be the infimum of the \(\eps>0\) such that every loop of \(\cL\) of diameter larger than \(2\eps\) has distance at most \(\eps\) from some loop of \(\cL'\), and conversely.
\item For \(\Z^2\) let \(d_*(\cL,\cL')\) be the infimum of the \(\eps>0\) for which there is a bijection between a part of \(\cL\) and a part of \(\cL'\) that contains all loops of diameter larger than \(2\eps\) on both sides, and such that matched loops have distance at most \(\eps\). Here a loop can occur several times in a collection.
\end{itemize}
Both are metrics, since a loop of diameter larger than \(2(\eps+\eps')\) can only have distance at most \(\eps\) from loops of diameter larger than \(2\eps'\), and since matchings can be composed. Both spaces are separable. The convergence proved in \cite{CN} and in \cite{OAI} implies convergence in law for \(d_*\): if two collections have distance at most \(\eps\) for the Hausdorff metric used in \cite{CN}, or if there is an \(\eps\)-matching between them in the sense of \cite{OAI}, then their distance \(d_*\) is at most \(C\eps\), where \(C\) depends only on the normalization of \(\Delta\). We use the following two facts, which are clear from the definition.
\begin{enumerate}[label=(\alph*)]
\item If all loops of diameter at most \(\eps\) are removed from \(\cL\), then \(\cL\) changes by at most \(\eps/2\) in \(d_*\).
\item For \(\lambda\in[\frac12,2]\) we have \(d_*(\lambda\cL,\cL)\le C|\lambda-1|\), since \(\Delta(\lambda z,z)\le C|\lambda-1|\) for all \(z\).
\end{enumerate}

\begin{proof}[Proof of (ii)]
Let \(\cL_t\) be the collection of all loops of \(\omega\), scaled by \(1/t\), and \(\mu\) the law of the full-plane \(\CLE_6\). Let \(G_1,G_2,\dots\) be the finite unions of open balls with rational radii around the points of a countable dense set, and \(F_{i,l}(\cL)=\min(1,l\,d_*(\cL,G_i^c))\) for \(l\in\N\). If laws \(\mu_t\) satisfy \(\int F_{i,l}\,\dd\mu_t\to\int F_{i,l}\,\dd\mu\) for all \(i,l\), then \(\liminf\mu_t(G_i)\ge\mu(G_i)\) for all \(i\). Every open set is an increasing union of sets \(G_i\), so \(\mu_t\to\mu\) weakly. Hence it is enough to show that for almost every \(p\) we have \(E_pF(\cL_t)\to\int F\,\dd\mu\) for all \(F=F_{i,l}\).

Such an \(F\) has values in \([0,1]\) and Lipschitz constant \(l\). For \(\eps>0\) let \(F^\eps(\cL)\) be the value of \(F\) after removing from \(\cL\) all loops of diameter at most \(\eps\). By (a) \(|F-F^\eps|\le l\eps/2\). A loop of \(\cL_t\) with spherical diameter larger than \(\eps\) comes from a loop of \(\omega\) of diameter at least \(c_\eps t\). This loop is a component of the boundary of an open cluster of \(V\) and is determined by this cluster, whose diameter is at least \(c_\eps t-2\). So for large \(t\) the function \(F^\eps(\cL_t)\) is measurable with respect to \(\cF_{c_\eps t/2}(V)\), and by Theorem~\ref{thm:info} and \eqref{eq:a}
\[
 \Var\bigl(E_pF^\eps(\cL_t)\bigr)\le C_\eps t^{-a}.
\]
As before, for almost every \(p\) and all \(\ell\), all \(i,l\) and all rational \(\eps>0\), \(E_pF^\eps(\cL_{t_k})-\E F^\eps(\cL_{t_k})\to0\) as \(k\to\infty\). So \(\limsup_k|E_pF(\cL_{t_k})-\E F(\cL_{t_k})|\le l\eps\) for all \(\eps\). Since \(\E F(\cL_{t_k})\to\int F\,\dd\mu\), we get \(E_pF(\cL_{t_k})\to\int F\,\dd\mu\). For \(t\in[t_k,t_{k+1}]\) we have \(\cL_t=(t_k/t)\cL_{t_k}\), and by (b) \(|F(\cL_t)-F(\cL_{t_k})|\le Cl/\ell\). Let \(k\to\infty\) and then \(\ell\to\infty\).
\end{proof}

\begin{remark}
Let \(D\) be a Jordan domain, and consider the loops in a lattice approximation of \(tD\) with closed boundary. If their annealed law converges, then Theorem~\ref{thm:info} shows in the same way that the quenched law converges weakly to the same limit in probability, and, for each fixed sequence \(t_k\) with \(\sum_kt_k^{-a}<\infty\), almost surely along this sequence.
\end{remark}

\section{Second moments of quenched arm probabilities}\label{sec:second}

\subsection{A first bound}

For a point \(x\) on the boundary of a half-plane that is bounded by a lattice line, let \(H(x;d,\ell)\) be the event that there are an open arm and a closed arm from distance \(d\) to distance \(\ell\) of \(x\) in the half-plane.

\begin{lemma}\label{lem:first}
Let \(\eps>0\). There is \(C_\eps\) such that for every admissible environment, all \(v\), \(x\), \(n\ge1\) and \(\ell\ge d\ge1\)
\[
 \E\bigl[P_p(A_4(v;n))^2\bigr]\le C_\eps\,n^\eps\alpha_4(n)^2,\qquad
 \E\bigl[P_p(H(x;d,\ell))^2\bigr]\le C_\eps\Bigl(\frac\ell d\Bigr)^{\eps}\Bigl(\frac d\ell\Bigr)^2 .
\]
\end{lemma}

\begin{proof}
Let \(M\ge2\) be an integer and \(I=\lfloor\log n/\log M\rfloor\). For \(i_0<i\le I\), where \(M^{i_0}\ge r_4\), the four arms cross the annulus \(D_i=B(v,M^i)\setminus B(v,M^{i-1})\). Let \(A(D_i)\) be this event. Under \(P_p\) the configurations in the \(D_i\) are independent, and the environments in the \(D_i\) are independent. So \(\E[P_p(A_4(v;n))^2]\le\prod_i\E[P_p(A(D_i))^2]\). By Theorem~\ref{thm:info} and \eqref{eq:a}
\[
 \E\bigl[P_p(A(D_i))^2\bigr]\le\alpha_4(M^{i-1},M^i)^2+CM^{-a(i-1)}\le\alpha_4(M^{i-1},M^i)^2\bigl(1+C_MM^{-ai}\bigr),
\]
because \(\alpha_4(M^{i-1},M^i)\ge c_M>0\). The product of the last factors is bounded by a constant that depends on \(M\). By \eqref{eq:qm} \(\prod_i\alpha_4(M^{i-1},M^i)\le C_MC^I\alpha_4(n)\), where \(C\) does not depend on \(M\). Since \(C^{2I}\le n^{2\log C/\log M}\), the first claim follows if \(M\) is large. For the second claim use half-annuli of ratio \(M\) between \(d\) and \(\ell\), and that the probability of \(H(x;r,s)\) is of order \(r/s\).
\end{proof}

By \eqref{eq:four}, with \(\eps=\delta\),
\begin{equation}\label{eq:fourq}
 \E\bigl[P_p(A_4(v;n))^2\bigr]\le Cn^{-2-\delta}
\end{equation}
for every admissible environment.

\subsection{Proof of Theorem~\ref{thm:arms}(i)}

Fix \(j\) and write \(A=A_j(r,n)\), \(\alpha=\alpha_j(r,n)\) and \(\kappa(r,n)=\E[P_p(A)^2]/\alpha^2\). If \(n<64r\), then \(\alpha\ge c\). So let \(n\ge64r\). All estimates are trivial if \(n\) is bounded, so we may also assume that \(n\) is large. Let \(U_k=\{v:|v|\le2^kr\}\) for \(1\le k\le k_*\), where \(k_*\) is the largest integer with \(2^{k_*}r\le n/4\), and let \(U_{k_*+1}=\La_n\). Then \(2^{k_*}r>n/8\). Let \(X_k=P_{p^{U_k}}(A)\). This is a martingale, and
\begin{equation}\label{eq:mart}
 \E[P_p(A)^2]=\E[X_1^2]+\sum_{k=1}^{k_*}\E[(X_{k+1}-X_k)^2].
\end{equation}

\emph{First term.} The event \(A\) is contained in \(A_j(2r,n)\), which depends only on sites outside \(\La_{2r}\), where \(p^{U_1}=\frac12\). So \(X_1\le\alpha_j(2r,n)\le C\alpha\).

\emph{Bulk terms.} Let \(1\le k<k_*\) and \(R=2^kr\), and let \(v\in U_{k+1}\setminus U_k\), so that \(R<|v|\le2R\le n/4\). If \(v\) is pivotal for \(A\), then \(A_j(r,\frac34R)\), \(A_4(v;\frac R4-2)\) and \(A_j(\frac94R,n)\) occur. The first and the third occur since \(A\) occurs for one of the two states of \(v\). The four arms at a pivotal site are standard for \(j=1\) and for alternating colours. The three events depend on disjoint sets of sites, and \(p^{U_{k+1}}=\frac12\) outside \(\La_{2R}\). By independence, \eqref{eq:fourq} and \eqref{eq:qm}
\begin{align*}
 \E\bigl[P_{p^{U_{k+1}}}(v\piv)^2\bigr]
 &\le\E\bigl[P_p(A_j(r,\tfrac34R))^2\bigr]\cdot CR^{-2-\delta}\cdot\alpha_j(\tfrac94R,n)^2\\
 &\le CR^{-2-\delta}\,\kappa(r,\tfrac34R)\,\alpha^2 .
\end{align*}
There are at most \(CR^2\) such \(v\), and \eqref{eq:piv} gives
\begin{equation}\label{eq:bulk}
 \E[(X_{k+1}-X_k)^2]\le C(2^kr)^{-\delta}\,\kappa(r,\tfrac34\,2^kr)\,\alpha^2\qquad(1\le k<k_*).
\end{equation}

\emph{Last term.} Let \(v\in\La_n\setminus U_{k_*}\), so that \(|v|>n/8\), and let \(d=n-|v|+1\). If \(d\ge n/64\) and \(v\) is pivotal, then \(A_j(r,n/16)\) and \(A_4(v;n/100)\) occur. The sum of \(\E[P_p(v\piv)^2]\) over these \(v\) is at most \(Cn^{-\delta}\kappa(r,n/16)\alpha^2\).

Let \(d<n/64\). Let \(v^*\) be the point next to \(v\) on the nearest side of \(\La_n\), and \(\ell\) the maximum of \(1\) and the distance from \(v^*\) to the nearest corner \(x_c\) of \(\La_n\). Then \(\ell\ge cd\). If \(v\) is pivotal, then the following events occur, and they depend on disjoint sets of sites:
\begin{itemize}[itemsep=1pt,topsep=3pt]
\item \(A_j(r,n/16)\) and \(A_4(v;d/2)\);
\item \(H(v^*;2d,\ell/2)\) in \(\La_n\), if \(\ell>8d\);
\item an arm in \(\La_n\) from distance \(2\ell\) to distance \(n/32\) of \(x_c\), if \(\ell<n/200\).
\end{itemize}
For the second, let \(\gamma_1\) be the arm of \(A\) through \(v\), when \(v\) is in the state for which \(A\) occurs. One of its parts joins \(v\) to \(\partial\La_r\). We need an arm of the other colour from \(v\) to distance of order \(n\). For even \(j\) let \(\gamma_2\) and \(\gamma_j\) be the neighbours of \(\gamma_1\), which are equal if \(j=2\). Changing \(v\) destroys \(A\), so by duality a path of the other colour that contains \(v\) joins \(\gamma_2\) to \(\gamma_j\). It joins \(v\) to \(\gamma_2\), and following \(\gamma_2\) we get to \(\partial\La_r\). For \(j=1\) there is a closed path through \(v\) that separates \(\La_r\) from \(\partial\La_n\) in \(\La_n\). This path surrounds \(0\), so it contains a point on the coordinate half-axis opposite to the side of \(v\). The distance of this point from \(v\) is at least \(|v|\ge\frac{63}{64}n\), so the path joins \(v\) to distance at least \(n/2\) from \(v^*\). By RSW the third event has probability at most \(C(\ell/n)^{c_1}\), and the second moment of its quenched probability is not larger. By Lemma~\ref{lem:first} with \(\eps\le\delta/2\) and by \eqref{eq:fourq}
\[
 \E\bigl[P_p(v\piv)^2\bigr]\le C\,d^{-2-\delta}\Bigl(\frac d\ell\Bigr)^{2-\eps}\Bigl(\frac\ell n\Bigr)^{c_1}\kappa(r,\tfrac n{16})\,\alpha^2 .
\]
There are at most \(C2^{x+y}\) sites \(v\) with \(d\in[2^x,2^{x+1})\) and \(\ell\in[2^y,2^{y+1})\), and \(x\le y+C\). The sum over \(x\) and then over \(y\) is at most
\[
 C\sum_{2^y\le n}2^{-\delta y}\Bigl(\frac{2^y}n\Bigr)^{c_1}\kappa(r,\tfrac n{16})\,\alpha^2\le Cn^{-c_2}\kappa(r,\tfrac n{16})\,\alpha^2
\]
with \(c_2>0\). So with \(c_3=\frac12\min(\delta,c_2,a)\)
\begin{equation}\label{eq:last}
 \E[(X_{k_*+1}-X_{k_*})^2]\le Cn^{-c_3}\,\kappa(r,\tfrac n{16})\,\alpha^2 .
\end{equation}

\emph{Conclusion.} Let \(g_K=\sup\{\kappa(r,s):r\le s\le2^Kr\}\). By \eqref{eq:mart}, \eqref{eq:bulk} and \eqref{eq:last} \(g_K\le C+C\sum_{0\le k<K}(2^kr)^{-c_3}g_k\). By the discrete Gronwall inequality \(g_K\le C\exp(C\sum_k2^{-c_3k})\), uniformly in \(K\) and \(r\). \qed

\medskip
Since \(\kappa\) is bounded, \eqref{eq:bulk} and \eqref{eq:last} also show that for \(2r\le R\le n\)
\begin{equation}\label{eq:tail}
 \E\bigl(P_p(A_j(r,n))-P_{p^{\La_R}}(A_j(r,n))\bigr)^2\le CR^{-c_3}\alpha_j(r,n)^2 .
\end{equation}
For \(n<64r\) this follows from Theorem~\ref{thm:info} and \(\alpha_j(r,n)\ge c\). The proof applies without change to the event \(0\leftrightarrow\partial\La_n\), with \(U_k=\La_{2^k}\). So \(\E[P_p(0\leftrightarrow\partial\La_n)^2]\le C\pi(n)^2\), and \eqref{eq:tail} holds for this event with \(\pi(n)\) in place of \(\alpha_j(r,n)\).

\section{Arm exponents for almost every environment}\label{sec:exponents}

\begin{proof}[Proof of Theorem~\ref{thm:arms}(ii), upper bound]
By Markov's inequality \(P_p(A_j(r,n))>n^\eps\alpha_j(r,n)\) has probability at most \(n^{-\eps}\). By the Borel--Cantelli lemma, for almost every \(p\), all \(r\) and all rational \(\eps>0\) we have \(P_p(A_j(r,2^l))\le2^{\eps l}\alpha_j(r,2^l)\) for all large \(l\). Since \(P_p(A_j(r,n))\) decreases in \(n\) and \(\alpha_j(r,n)\asymp\alpha_j(r,2n)\), this extends to all large \(n\).
\end{proof}

\begin{proof}[Lower bound]
Let \(M\ge64\) be a power of \(64\) and \(s_i=M^i\). Let \(Y_i\) be the event of \cite[Theorem~10]{N} for the annulus \(\La_{s_{i+1}/4}\setminus\La_{4s_i}\): there are \(j\) arms with the prescribed colours, which are well separated at both ends with a fixed separation constant \(\eta\), land in fixed disjoint arcs of the two boundaries, and are extended across small boxes on the other side of the boundaries. As in \cite[Section~2]{N}, the state of the end sites of a crossing on the boundary of its region is not prescribed. So the arms depend only on the sites strictly between the two boundaries of the annulus, and the extensions only on the interior of the boxes. The constant \(\eta\) and the arcs, relative to the radii, depend only on \(j\) and not on \(M\).

In \(\La_{4s_i}\setminus\La_{s_i/4}\) fix \(j\) disjoint corridors, one for each arm, which join the landing arcs of \(Y_{i-1}\) at radius \(s=s_i/4\) to those of \(Y_i\) at radius \(s=4s_i\). The landing arcs \(I\) have length \(\eta s\), and their mutual distance and their distance from the corners are at least \(2\sqrt\eta\,s\). Here \(\eta\) is so small that \(j\) such arcs fit, and \(s\) is large. Within distance \(\sqrt\eta\,s\) of the boundary of radius \(s\) the corridor of \(I\) is the strip \(I\times[0,\sqrt\eta\,s]\). For every landing point \(z\in I\) the extension of the arm crosses a box of width \(\sqrt\eta\,s\) that extends by \(\eta s\) from \(z\) in both directions along the boundary. This box contains the strip, so the extension contains a path that crosses the strip in the direction of the arc. Let \(J_i^+\) (\(J_i^-\)) be the event that all corridors for open (closed) arms are crossed lengthwise by a path of this colour. These paths meet the extensions at both ends.

This is the construction in the proof of quasi-multiplicativity \cite[Propositions~11 and~16]{N}, and it works for every fixed environment. An arm of \(Y_h\), its extensions and their connections depend only on the annulus of \(Y_h\) and on the balls of radius \(\sqrt\eta\,s\) around its landing points. These balls do not meet the corridors of the other arms. So the \(Y_h\) are independent under \(P_p\), and so are the \(J_h^\pm\). Let \(\cA^+\) and \(\cA^-\) be the unions of the corridors for open and for closed arms, and \(\cA\) the set of all other sites. The events for the open arms of all \(Y_h\) are increasing and depend only on \(\cA\cup\cA^+\), those for the closed arms are decreasing and depend only on \(\cA\cup\cA^-\), and the \(J_h^+\) and \(J_h^-\) depend only on \(\cA^+\) and \(\cA^-\). These are the hypotheses of the generalized FKG inequality \cite[Lemma~12]{N}, which holds for every product measure. Hence for every \(p\) and \(i<i'\)
\begin{equation}\label{eq:chain}
 P_p(A_j(s_i,s_{i'}))\ge\prod_{h=i}^{i'}P_p(Y_h)\,P_p(J_h^+)\,P_p(J_h^-).
\end{equation}

By arm separation and RSW \(\Pp(Y_h)\ge c_j\alpha_j(s_h,s_{h+1})\) and \(\Pp(J_h^\pm)\ge c_j\), where \(c_j\) does not depend on \(M\). Each arm of \(Y_h\), without its end sites, lies together with its extensions in one cluster, and so \(Y_h\) and \(J_h^\pm\) are determined by the clusters of diameter at least \(cs_h\) in the regions where they are defined. By Theorem~\ref{thm:info} and \eqref{eq:a} the variances of their quenched probabilities are at most \(Cs_h^{-a}\). By Chebyshev's inequality and the Borel--Cantelli lemma there is \(i_0(p,M)\), almost surely finite, such that for \(h\ge i_0(p,M)\) these quenched probabilities are at least half of the annealed ones. By \eqref{eq:chain} and since \(\prod_h\alpha_j(s_h,s_{h+1})\) is at least the arm probability of the union of the annuli, there is \(c(M)>0\) such that for \(i\ge i_0(p,M)\) and \(n\ge s_i\)
\begin{equation}\label{eq:lower}
 P_p(A_j(s_i,n))\ge c(M)\Bigl(\frac{c_j^3}8\Bigr)^{\log n/\log M}\alpha_j(s_i,n).
\end{equation}

Let \(r_0(p,j)=64^{\,i_0(p,64)}\), where \(i_0(p,64)\) depends on \(j\) and is taken so large that \(r_0(p,j)\ge r_j\). Let \(r\ge r_0(p,j)\), let \(M\) be a power of \(64\), and choose \(i\ge i_0(p,M)\) with \(s_i=M^i\ge r\). We can run the chain in \eqref{eq:chain} with ratio \(64\) from \(r_0(p,j)\) to \(s_i\), and with ratio \(M\) from there on. All factors are positive, and those with ratio \(M\) are bounded as in \eqref{eq:lower}. Since \(A_j(r_0(p,j),n)\subset A_j(r,n)\), we get
\[
 P_p(A_j(r,n))\ge c(p,r,M)\Bigl(\frac{c_j^3}8\Bigr)^{\log n/\log M}\alpha_j(r,n),\qquad c(p,r,M)>0 .
\]
As \(M\) is arbitrary, \(P_p(A_j(r,n))\ge\alpha_j(r,n)\,n^{-o(1)}\). For \(j=1\) the same proof applies, with one corridor, \(\cA^-=\emptyset\), \(J_h^-\) the sure event, and the usual FKG inequality.
\end{proof}

\begin{proof}[Proof of (iii) in Theorems~\ref{thm:limit} and~\ref{thm:square}]
For fixed \(r\) we have \(\alpha_1(r,n)=n^{-5/48+o(1)}\) and \(\alpha_j(r,n)=n^{-(j^2-1)/12+o(1)}\) for even \(j\), by \cite{LSW,SW} for \(\T\) and by \cite[Corollary~1.3]{OAI} for \(\Z^2\). Apply Theorem~\ref{thm:arms}(ii).
\end{proof}

\section{The local amplitude: proof of Theorem~\ref{thm:amp}}\label{sec:amp}

\emph{Convergence.} Let \(f_n\) be the indicator of \(0\leftrightarrow\partial\La_n\), let \(Z_n=E_pf_n/\pi(n)\), and \(Z_n^R=\E[Z_n\mid p|_{\La_R}]\) for \(R<n\). By \eqref{eq:tail} for the event \(0\leftrightarrow\partial\La_n\), \(\E(Z_n-Z_n^R)^2\le CR^{-c_3}\). By Section~\ref{sec:fourier}
\[
 Z_n^R=\sum_{S\subset\La_R}\frac{\hat f_n(S)}{\pi(n)}\prod_{v\in S}(2p_v-1),\qquad\frac{\hat f_n(S)}{\pi(n)}=\frac{\E[\chi_Sf_n]}{\pi(n)}=\E[\chi_S\mid0\leftrightarrow\partial\La_n].
\]
By Kesten's theorem \cite{K86}, see also \cite{Hi}, the last expression converges to \(\nu(\chi_S)\) as \(n\to\infty\). So \(Z_n^R\) converges to
\[
 W_R=\sum_{S\subset\La_R}\nu(\chi_S)\prod_{v\in S}(2p_v-1),
\]
uniformly in \(p\), and \(\limsup_n\E(Z_n-W_R)^2\le CR^{-c_3}\). Hence \((Z_n)\) is a Cauchy sequence in \(L^2(\Pp)\). Its limit \(W\) satisfies \(W\ge0\), \(\E W=\lim\E Z_n=1\) and \(\E(W-W_R)^2\le CR^{-c_3}\).

\emph{Variance.} The products \(\prod_{v\in S}(2p_v-1)\) for different \(S\) are orthogonal, with second moments \(\rho_S\). So \(\E W_R^2=\sum_{S\subset\La_R}\rho_S\,\nu(\chi_S)^2\), and \(R\to\infty\) gives \eqref{eq:varW}. In fact \(W\) is the sum of the orthogonal series \(\sum_S\nu(\chi_S)\prod_{v\in S}(2p_v-1)\) over all finite \(S\).

\emph{Every site has an influence.} We show that \(\nu(\chi_v)>0\) for every \(v\in V\). Then \(\Var W\ge\sum_v4\Var p_v\,\nu(\chi_v)^2\) is positive if \(\Var p_v>0\) for some \(v\). Since \(f_n\) is increasing, \(\E[\chi_vf_n]=\frac12\Pp(v\text{ is pivotal for }f_n)\). Fix \(v\), let \(R\) be large, depending on \(v\), and let \(n>R\). Let \(D\) be the event that some \(x\in\partial\La_R\) is joined to \(\partial\La_n\) by an open path which is outside \(\La_R\) after \(x\). If \(0\leftrightarrow\partial\La_n\), then \(D\) occurs, by the last visit of a path to \(\La_R\). On \(D\) choose such an \(x\), and change \(\omega\) only in \(\La_R\), so that the open sites of \(\La_R\) are exactly those of an induced path from \(0\) through \(v\) to \(x\) whose part from \(0\) to \(v\) lies in \(\La_{R-1}\). Then \(v\) is pivotal for \(f_n\): if \(v\) is open, then \(0\leftrightarrow\partial\La_n\), and if \(v\) is closed, then the cluster of \(0\) is the part of the path before \(v\), which has no neighbour outside \(\La_R\). At most \(2^{|\La_R|}\) configurations are mapped to the same one. So \(\Pp(v\text{ is pivotal for }f_n)\ge2^{-|\La_R|}\,\Pp(D)\ge2^{-|\La_R|}\,\pi(n)\). Divide by \(2\pi(n)\) and let \(n\to\infty\).

It remains to find the path. Let \(d(\cdot,\cdot)\) be the graph distance and \(\gamma\) a geodesic from \(0\) to \(v\). Take a shortest path from \(0\) to \(x\) in the graph induced by \(\gamma\cup\{y\in\La_R:d(0,y)>d(0,v)\}\). It is an induced path, and it passes through \(v\), the only site at distance \(d(0,v)\) from \(0\) in this graph. For \(\Z^2\) let \(v\) be the edge \(ab\) with \(d(0,b)=d(0,a)+1\). Open exactly the edges of a geodesic from \(0\) to \(a\), the edge \(v\), and the edges of a simple path from \(b\) to \(x\) in \(\{y\in\La_R:d(0,y)\ge d(0,b)\}\). If \(v\) is closed, the cluster of \(0\) is the geodesic from \(0\) to \(a\).

\emph{Identical distribution.} If all \(p_v\) have the same law and \(\rho=4\Var p_v\), then \(\Var W=\sum_{k\ge1}a_k\rho^k\) with \(a_k=\sum_{|S|=k}\nu(\chi_S)^2\ge0\) and \(a_1>0\). The series is finite for every \(\rho\in[0,1)\), so it is continuous and strictly increasing there. If \(\Pp(p_v=0)>0\), then with positive probability \(p_v=0\) for \(v=0\), or for the four edges at \(0\) in the case of \(\Z^2\). Then \(Z_n=0\) for all \(n\ge1\), and so \(\Pp(W=0)>0\).

\emph{Positivity.} Now let \(0<p_v<1\) almost surely for all \(v\). Choose \(n_i\) with \(Z_{n_i}\to W\) almost surely, so that \(W=\limsup_iZ_{n_i}\) almost surely. If two environments \(p\) and \(\tilde p\) with values in \((0,1)\) differ at finitely many sites only, then \(P_p(A)\ge c(p,\tilde p)P_{\tilde p}(A)\) for all events \(A\), with \(c(p,\tilde p)>0\). So up to null sets the event \(\{\limsup_iZ_{n_i}=0\}\) does not depend on any finite set of the \(p_v\). By Kolmogorov's law it has probability \(0\) or \(1\), and since \(\E W=1\) it has probability \(0\). \qed

\section{The fluctuations of a crossing probability}\label{sec:cross}

\begin{proof}[Proof of Proposition~\ref{prop:cross}]
Let \(f=\1_{Q_n}\), and let \(\cS\) be the spectral sample of \(2f-1\). This is a random set of sites with \(\Pp(\cS=S)=4\hat f(S)^2\) for \(S\ne\emptyset\). By \eqref{eq:var}
\[
 \tfrac14\,\E\bigl[\rho_0^{|\cS|};\cS\ne\emptyset\bigr]\le\Var(P_p(Q_n))\le\tfrac14\,\E\bigl[\rho^{|\cS|};\cS\ne\emptyset\bigr].
\]
Let \(\lambda_s=s^2\alpha_4(s)\). By \cite[Theorem~1.1 and (7.3)]{GPS} \(\E|\cS|\asymp\lambda_n\), and
\[
 \Pp(0<|\cS|<c\lambda_s)\le C\Bigl(\frac{\lambda_n}n\Bigr)^2\Bigl(\frac s{\lambda_s}\Bigr)^2\qquad(1\le s\le n).
\]
By \cite[(2.5) and (2.6)]{GPS} \(\lambda_s\ge cs^{\delta_1}\) with \(\delta_1>0\). We take the constant \(c\) in \(c\lambda_s\) so small that \(c\lambda_1\le1\).

For the upper bound split according to \(|\cS|\in[c\lambda_{2^l},c\lambda_{2^{l+1}})\). The part \(|\cS|\ge c\lambda_n\) contributes at most \(\rho^{c\lambda_n}\), which is at most \(C(\lambda_n/n)^2\). So
\[
 \Var(P_p(Q_n))\le C\Bigl(\frac{\lambda_n}n\Bigr)^2\Bigl(1+\sum_{l\ge0}\rho^{c\lambda_{2^l}}\,2^{2l}\Bigr)\le C\Bigl(\frac{\lambda_n}n\Bigr)^2=Cn^2\alpha_4(n)^2 .
\]
For the lower bound keep only the sets with one element. Since \(f\) is increasing, \(\hat f(\{v\})=\frac12\Pp(v\piv)\), and \(\sum_v\Pp(v\piv)=\E|\cS|\). By the Cauchy--Schwarz inequality
\[
 \Var(P_p(Q_n))\ge\frac{\rho_0}4\sum_v\Pp(v\piv)^2\ge\frac{c\rho_0}{n^2}\Bigl(\sum_v\Pp(v\piv)\Bigr)^2\ge\frac{c\rho_0\lambda_n^2}{n^2}.
\]
On \(\T\) we have \(\alpha_4(n)=n^{-5/4+o(1)}\) \cite{SW}.
\end{proof}

\section{Limits of the results}\label{sec:limits}

The proofs use that the average over the environment is exactly critical percolation. If the \(p_v\) are independent but do not all have mean \(\frac12\), the averaged model is an inhomogeneous percolation model, and we make no statement. For random-cluster models with \(q\ne1\) the average over independent edge parameters is not a random-cluster model, and the method does not apply. For results on such models with weak disorder see \cite{AM}. We have not studied the quenched near-critical regime, in which all parameters are shifted by a small amount.

\section*{AI assistance}
AI tools were used to develop the proofs, search the literature, carry out separate informal checks of the arguments and draft the manuscript. These checks do not constitute peer review or formal verification.


\begin{thebibliography}{99}\small
\bibitem{ARG} D. Ahlberg, D. de la Riva and S. Griffiths. \emph{On the rate of convergence in quenched Voronoi percolation}. Electronic Journal of Probability \textbf{26} (2021), 1--26. \href{https://doi.org/10.1214/21-EJP712}{doi:10.1214/21-EJP712}.
\bibitem{AGMT} D. Ahlberg, S. Griffiths, R. Morris and V. Tassion. \emph{Quenched Voronoi percolation}. Advances in Mathematics \textbf{286} (2016), 889--911. \href{https://doi.org/10.1016/j.aim.2015.09.005}{doi:10.1016/j.aim.2015.09.005}.
\bibitem{AM} E. Avérous and R. Mahfouf. \emph{The near-critical random bond FK-percolation model}. Preprint (2025). \href{https://arxiv.org/abs/2509.08938v1}{arXiv:2509.08938v1}.
\bibitem{BKS} I. Benjamini, G. Kalai and O. Schramm. \emph{Noise sensitivity of Boolean functions and applications to percolation}. Publications Mathématiques de l'IHÉS \textbf{90} (1999), 5--43. \href{https://doi.org/10.1007/BF02698830}{doi:10.1007/BF02698830}.
\bibitem{CN} F. Camia and C. M. Newman. \emph{Two-dimensional critical percolation: the full scaling limit}. Communications in Mathematical Physics \textbf{268} (2006), 1--38. \href{https://doi.org/10.1007/s00220-006-0086-1}{doi:10.1007/s00220-006-0086-1}.
\bibitem{GPS} C. Garban, G. Pete and O. Schramm. \emph{The Fourier spectrum of critical percolation}. Acta Mathematica \textbf{205} (2010), 19--104. \href{https://doi.org/10.1007/s11511-010-0051-x}{doi:10.1007/s11511-010-0051-x}. Numbers refer to \href{https://arxiv.org/abs/0803.3750}{arXiv:0803.3750}.
\bibitem{Harris} A. B. Harris. \emph{Effect of random defects on the critical behaviour of Ising models}. Journal of Physics C: Solid State Physics \textbf{7} (1974), 1671--1692. \href{https://doi.org/10.1088/0022-3719/7/9/009}{doi:10.1088/0022-3719/7/9/009}.
\bibitem{Hi} M. Hillairet. \emph{Short, quantitative construction of the IIC in planar percolation}. Preprint (2025). \href{https://arxiv.org/abs/2509.18852v3}{arXiv:2509.18852v3}.
\bibitem{HS} N. Holden and X. Sun. \emph{Convergence of uniform triangulations under the Cardy embedding}. Acta Mathematica \textbf{230} (2023), 93--203. \href{https://doi.org/10.4310/ACTA.2023.v230.n1.a2}{doi:10.4310/ACTA.2023.v230.n1.a2}. \href{https://arxiv.org/abs/1905.13207}{arXiv:1905.13207}.
\bibitem{Jardine} J. Jardine. \emph{Independent audit of OpenAI's math release (openai/math): final report, version~3}. Zenodo, October 28, 2026. \href{https://doi.org/10.5281/zenodo.23748731}{doi:10.5281/zenodo.23748731}.
\bibitem{K86} H. Kesten. \emph{The incipient infinite cluster in two-dimensional percolation}. Probability Theory and Related Fields \textbf{73} (1986), 369--394. \href{https://doi.org/10.1007/BF00776239}{doi:10.1007/BF00776239}.
\bibitem{K87} H. Kesten. \emph{Scaling relations for 2D-percolation}. Communications in Mathematical Physics \textbf{109} (1987), 109--156. \href{https://doi.org/10.1007/BF01205674}{doi:10.1007/BF01205674}.
\bibitem{LSW} G. F. Lawler, O. Schramm and W. Werner. \emph{One-arm exponent for critical 2D percolation}. Electronic Journal of Probability \textbf{7} (2002), paper no.~2, 1--13. \href{https://doi.org/10.1214/EJP.v7-101}{doi:10.1214/EJP.v7-101}.
\bibitem{N} P. Nolin. \emph{Near-critical percolation in two dimensions}. Electronic Journal of Probability \textbf{13} (2008), 1562--1623. \href{https://doi.org/10.1214/EJP.v13-565}{doi:10.1214/EJP.v13-565}. Numbers refer to \href{https://arxiv.org/abs/0711.4948}{arXiv:0711.4948}.
\bibitem{OAI} OpenAI. \emph{Square-lattice FK interfaces and nested loops for \(1\le q<4\)}. Preprint, OpenAI Math Release, September 23, 2026. \href{https://github.com/openai/math/blob/4eaee87548250b2682affda7d05d947c05554bae/preprints/Square-lattice-FK-interfaces-and-nested-loops-for-1-leq-q-lt-4-September-23-2026/paper.pdf}{PDF at commit \texttt{4eaee87}}.
\bibitem{Jordan} Y. R. Pei. \emph{Critical random-cluster loops with free boundary conditions converge to nested CLE in Jordan domains}. Zenodo (2026). \href{https://doi.org/10.5281/zenodo.25566154}{doi:10.5281/zenodo.25566154}.
\bibitem{Pom} C. Pommerenke. \emph{Boundary Behaviour of Conformal Maps}. Grundlehren der mathematischen Wissenschaften \textbf{299}, Springer, 1992. \href{https://doi.org/10.1007/978-3-662-02770-7}{doi:10.1007/978-3-662-02770-7}.
\bibitem{SS} O. Schramm and J. E. Steif. \emph{Quantitative noise sensitivity and exceptional times for percolation}. Annals of Mathematics \textbf{171} (2010), 619--672. \href{https://doi.org/10.4007/annals.2010.171.619}{doi:10.4007/annals.2010.171.619}. Numbers refer to \href{https://arxiv.org/abs/math/0504586}{arXiv:math/0504586}.
\bibitem{Smirnov} S. Smirnov. \emph{Critical percolation in the plane: conformal invariance, Cardy's formula, scaling limits}. Comptes Rendus de l'Académie des Sciences, Série I \textbf{333} (2001), 239--244. \href{https://doi.org/10.1016/S0764-4442(01)01991-7}{doi:10.1016/S0764-4442(01)01991-7}.
\bibitem{SW} S. Smirnov and W. Werner. \emph{Critical exponents for two-dimensional percolation}. Mathematical Research Letters \textbf{8} (2001), 729--744. \href{https://doi.org/10.4310/MRL.2001.v8.n6.a4}{doi:10.4310/MRL.2001.v8.n6.a4}.
\bibitem{V} H. Vanneuville. \emph{Quantitative quenched Voronoi percolation and applications}. Annales de l'Institut Fourier \textbf{75} (2025), 1649--1683. \href{https://doi.org/10.5802/aif.3710}{doi:10.5802/aif.3710}. Numbers refer to \href{https://arxiv.org/abs/1806.08448v4}{arXiv:1806.08448v4}.
\end{thebibliography}
\end{document}